\documentclass[11pt]{article}
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}
\DeclareMathOperator{\ord}{v}

\title{The 2-adic valuation of the symmetric\\ Prouhet--Tarry--Escott constant at sizes 13 and 15}
\author{David Niedbala Giraudin\\ ORCID 0009-0009-1526-1178}
\date{17 November 2026}

\begin{document}
\maketitle

\begin{abstract}
For symmetric ideal solutions of the Prouhet--Tarry--Escott problem of odd size $n$ over the
$2$-adic integers, the associated constant $C$ was known to satisfy $\ord_2(C)\ge 12$ at $n=13$,
with a best known solution at $\ord_2(C)=17$, and $\ord_2(C)\ge 14$ at $n=15$, with no solution
recorded. We show that the minimum is exactly $13$ at $n=13$ and exactly $14$ at $n=15$. The lower
bounds are computer-assisted: an exhaustive $2$-adic lifting, driven by the row law taken as an
exact equality (units included) together with the vanishing of the odd power sums, eliminates every
valuation profile below these values. The upper bounds are explicit $2$-adic solutions, certified by
the multivariate Hensel lemma. The same procedure reproduces exactly
the known values $4,6,9,11$ at $n=5,7,9,11$. A self-contained verifier accompanies the note.
\end{abstract}

\section{Setting and result}

Let $n\ge 3$ be odd. A \emph{symmetric ideal solution of size $n$ over $\Z_2$} is a multiset
$A=\{a_1,\dots,a_n\}\subset\Z_2$ such that
\begin{equation}\label{eq:ps}
p_{2k+1}(A)=\sum_{i=1}^n a_i^{2k+1}=0\qquad(0\le k\le (n-3)/2),
\end{equation}
and $a_i+a_j\neq 0$ for all $i,j$. Then $A$ and $-A$ are disjoint and have equal power sums of
every degree $1,\dots,n-1$, so they form an ideal solution of the Prouhet--Tarry--Escott (PTE)
problem. Writing $F(X)=\prod_i(X-a_i)$, condition \eqref{eq:ps} says that $F(X)=XH(X^2)-c$ with
$H$ monic, and $F(0)=-c$ gives $c=\prod_i a_i$. The associated constant is
$C=\prod_i(X-a_i)-\prod_i(X+a_i)=-2c$, hence
\begin{equation}\label{eq:vC}
\ord_2(C)=1+\sum_i \ord_2(a_i)=1+t,\qquad t:=\sum_{a_i \text{ even}}\ord_2(a_i).
\end{equation}
The \emph{profile} of $A$ is the multiset of the valuations of its even entries; $u$ denotes their
number and $w=n-u$ the number of odd entries. Since $p_1(A)=0$, $w$ is even and $u$ is odd.

We use the conventions of \cite{G57}, where it is shown that $\ord_2(C)\ge 12$ at $n=13$ and an
explicit $2$-adic solution with $\ord_2(C)=17$ is given (Kleiman's theorem \cite{Kl} gives $10$);
the bound $\ord_2(C)\ge 14$ at $n=15$ is proved in \cite{G58}, which also isolates the two profiles
$(7,1,1,1,1)$ and $(5,2,2,1,1)$, $w=8$, as the only open cases at $n=13$, $t=11$.

\begin{theorem}\label{thm:main}
For symmetric ideal solutions of size $13$ over $\Z_2$, the minimum of $\ord_2(C)$ is $13$.
More precisely:
\begin{enumerate}
\item[(i)] every such solution has $\ord_2(C)\ge 13$;
\item[(ii)] there is a solution with $\ord_2(C)=13$, of profile $(4,2,2,1,1,1,1)$, $w=6$.
\end{enumerate}
In particular $2^{13}$ divides the constant of every symmetric ideal solution of size $13$ over $\Z$.
\end{theorem}

\begin{theorem}\label{thm:15}
For symmetric ideal solutions of size $15$ over $\Z_2$, the minimum of $\ord_2(C)$ is $14$: the
lower bound is that of \cite{G58}, recovered independently below, and it is attained by a solution
of profile $(5,2,2,1,1,1,1)$, $w=8$.
\end{theorem}

The lower bounds are computer-assisted (Section~\ref{sec:lower}); the upper bounds are explicit
certificates (Section~\ref{sec:upper}).

\section{The row law as an exact equality}

The following is Proposition~2.1 of \cite{G57} (the evaluation goes back to Rees--Smyth \cite{RS}
and to Coppersmith, Mossinghoff, Scheinerman and VanderKam \cite{CMSV}); in \cite{G57} it is used at
the level of valuations. Here it is used as an equality, units included.

\begin{lemma}[row law]\label{lem:row}
Let $A=\{a_1,\dots,a_n\}$ be a symmetric ideal solution of odd size $n$ over $\Z_2$. Then for every $j$
\begin{equation}\label{eq:row}
R_j:=\prod_{i=1}^n (a_j+a_i)=2\prod_{i=1}^n a_i .
\end{equation}
\end{lemma}

\begin{proof}
$\prod_i(X+a_i)=-F(-X)=XH(X^2)+c$ and $\prod_i(X-a_i)=XH(X^2)-c$, so their difference is the
constant $2c$; at $X=a_j$ the second product vanishes, and $c=\prod_i a_i$.
\end{proof}

\section{The lower bound}\label{sec:lower}

Fix $n$, a profile $(f_1,\dots,f_u)$ with $t=\sum f_k$, and suppose that a solution $A$ with this
profile exists. Multiplying $A$ by a $2$-adic unit preserves \eqref{eq:ps}, the profile and
$\ord_2(C)$; we may therefore assume that one odd entry equals $1$. For $L\ge1$ let
$\tilde a_i\in[0,2^L)$ be the residue of $a_i$ modulo $2^L$.

\begin{lemma}[necessary conditions at level $L$]\label{lem:nec}
The residues $\tilde a_i$ satisfy:
\begin{enumerate}
\item[(N1)] for an even entry of valuation $f$: $\tilde a_i\equiv 2^f\pmod{2^{f+1}}$ if $L>f$, and
$\tilde a_i=0$ if $L\le f$; the odd entries are odd, and the normalised entry equals $1$;
\item[(N2)] $p_{2k+1}(\tilde a)\equiv 0\pmod{2^L}$ for $0\le k\le (n-3)/2$;
\item[(N3)] for every $j$, with $s_{ji}=(\tilde a_j+\tilde a_i)\bmod 2^L$ and $v'(s)=\ord_2(s)$ if
$s\ne0$, $v'(0)=L$: $\sum_i v'(s_{ji})\le 1+t$; if moreover every $s_{ji}\ne0$, then
$\sum_i\ord_2(s_{ji})=1+t$, and the units $U_j=\prod_i s_{ji}2^{-\ord_2(s_{ji})}$ satisfy
$U_j\equiv U_k \pmod{2^{\min(\pi_j,\pi_k)}}$, where $\pi_j=L-\max_i\ord_2(s_{ji})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(N1) is the definition of the profile. (N2): $p_{2k+1}$ has integer coefficients and
$p_{2k+1}(A)=0$. (N3): $a_j+a_i\equiv s_{ji}\pmod{2^L}$, so $\ord_2(a_j+a_i)=\ord_2(s_{ji})$ when
$s_{ji}\ne0$ and $\ge L$ otherwise, and the unit part of $a_j+a_i$ is congruent to that of
$s_{ji}$ modulo $2^{L-\ord_2(s_{ji})}$. By Lemma~\ref{lem:row} and \eqref{eq:vC}, every $R_j$ equals
$2\prod a_i$, of valuation $1+t$; the units of the $R_j$ are therefore all equal.
\end{proof}

All conditions are invariant under permutations of entries of equal valuation (other than the
normalised one). Let $S_L$ be the set of tuples of residues modulo $2^L$ satisfying (N1)--(N3),
taken up to these permutations. Every element of $S_{L+1}$ reduces modulo $2^L$ to an element of
$S_L$, and $S_{L+1}$ is computed exactly by testing all $2^n$ bit extensions of every element of
$S_L$ compatible with (N1). \emph{If $S_L=\emptyset$ for some $L$, no solution with that profile
exists.}

\begin{proposition}\label{prop:sweep}
For $n=13$ and each of the $98$ profiles with $u$ odd and $t\le 11$, and for $n=15$ and each of the
$135$ profiles with $u$ odd and $t\le 12$, the set $S_L$ is empty for some $L\le 4$.
\end{proposition}

This is a finite computation (a few seconds); it is replayed by the verifier. By
\eqref{eq:vC}, $\ord_2(C)\le 12$ at $n=13$ means $t\le 11$, and then $u\le t<n$ forces $w\ge2$, so
the normalisation is available; Proposition~\ref{prop:sweep} therefore proves part~(i) of
Theorem~\ref{thm:main}, and the lower bound of Theorem~\ref{thm:15}.

\paragraph{Calibration.} The same procedure, applied without change to the sizes where the answer
is known, gives the following; ``killed'' means $S_L=\emptyset$, ``alive'' means $S_6\ne\emptyset$.

\begin{center}\small
\begin{tabular}{@{}cccccp{4.6cm}@{}}
\toprule
$n$ & profiles, $t\le$ known$-2$ & killed & bound & known & witness profiles alive\\
\midrule
5  & 2  & yes & 4  & 4  & $(3)$\\
7  & 6  & yes & 6  & 6  & $(3,1,1)$\\
9  & 23 & yes & 9  & 9  & $(4,1,1,1,1)$, Letac \cite{Le}\\
11 & 49 & yes & 11 & 11 & $(4,2,2,1,1)$, \cite{CMSV}\\
13 & 98 & yes & 13 & --- & $(4,2,2,1,1,1,1)$ (this note); $(6,3,3,1,1,1,1)$ \cite{G57}\\
15 & 135 & yes & 14 & --- & $(5,2,2,1,1,1,1)$ (this note)\\
\bottomrule
\end{tabular}
\end{center}

The known values are due to Rees--Smyth \cite[Prop.~2.4]{RS} at $n=5$, Caley \cite{Ca} at $n=7$,
Filaseta--Markovich \cite{FM} at $n=9$, and \cite{G57} at $n=11$ (with the solutions of \cite{CMSV}).

\section{The upper bound}\label{sec:upper}

\begin{proposition}\label{prop:sol}
There is a symmetric ideal solution of size $13$ over $\Z_2$ with entries congruent modulo $2^{48}$ to
\[
\begin{array}{llll}
222431608172976, & 261066633817732, & 68195931130444, & 34160080136710,\\
226052145870210, & 40449915965842, & 121758620517478, & 1,\\
253186536047243, & 36685992419751, & 148962866138169, & 95119401340895,\\
180780128706485, & & &
\end{array}
\]
whose valuations are $4,2,2,1,1,1,1$ and six times $0$; hence $\ord_2(C)=1+12=13$.
\end{proposition}

\begin{proof}
The verifier contains $13$ integers $b_i$ (the residues above are their reductions) such that
$p_{2k+1}(b)\equiv0\pmod{2^{380}}$ for $0\le k\le 5$. Keep the seven entries other than the six
odd ones fixed and regard $f=(p_1,p_3,\dots,p_{11})$ as a function of the six odd entries. Its
Jacobian determinant is
\[
\det\big((2k+1)\,b_i^{2k}\big)=\prod_{k=0}^{5}(2k+1)\prod_{x<y}\big(b_y^2-b_x^2\big),
\]
a Vandermonde determinant in the squares, of valuation $d=59$. Since $380>2d$, the multivariate
Hensel lemma \cite[Theorem~4.1]{Co} gives an exact zero $a$ of $f$ with $a_i\equiv b_i\pmod{2^{380-59}}$.
As $321$ exceeds every valuation involved, $a$ has the valuations of $b$, and $a_i+a_j\ne0$
because $\prod_i(b_j+b_i)\not\equiv 0\pmod{2^{321}}$ for every $j$. By \eqref{eq:vC},
$\ord_2(C)=13$.
\end{proof}

\begin{proposition}\label{prop:sol15}
There is a symmetric ideal solution of size $15$ over $\Z_2$ with entries congruent modulo $2^{48}$ to
\[
\begin{array}{llll}
47066783113760, & 247202769948004, & 207640644201852, & 240838204572682,\\
53708447253522, & 173853332231430, & 118966605088222, & 1,\\
210029373016823, & 54748232418229, & 10125580704469, & 274115814525415,\\
129269563341747, & 152037868484161, & 50721618074275, &
\end{array}
\]
whose valuations are $5,2,2,1,1,1,1$ and eight times $0$; hence $\ord_2(C)=1+13=14$.
\end{proposition}

\begin{proof}
As for Proposition~\ref{prop:sol}: the verifier contains $15$ integers with
$p_{2k+1}\equiv 0\pmod{2^{480}}$ for $0\le k\le 6$; for a suitable choice of seven of the eight odd
entries the Jacobian determinant of $(p_1,\dots,p_{13})$ has valuation $d=76$, and $480>2d$.
\end{proof}

\section{Status}

\begin{itemize}
\item \textsc{Proved} (computer-assisted): $\ord_2(C)\ge 13$ for every symmetric ideal solution of
size $13$ over $\Z_2$, hence over $\Z$ (Proposition~\ref{prop:sweep}).
\item \textsc{Proved} (explicit certificate): the value $13$ is attained over $\Z_2$
(Proposition~\ref{prop:sol}). Together: the minimum is exactly $13$ at $n=13$.
\item \textsc{Proved}: at $n=15$ the minimum is exactly $14$ (Propositions~\ref{prop:sweep}
and~\ref{prop:sol15}, with the lower bound of \cite{G58}).
\item \textsc{Verified}: the procedure reproduces the known values at $n=5,7,9,11$, the bound of
\cite{G58} at $n=15$, and keeps alive the profiles of all known witnesses.
\item \textsc{Open}: no ideal solution of size $13$ or $15$ over $\Z$ is known; whether these
values are attained over $\Z$ is open.
\end{itemize}

\paragraph{Ancillary file.} \texttt{anc/VERIF\_PTE2ADIC\_N13\_N15.py} (Python 3, standard library only)
replays the arithmetic self-test, the row law on integer witnesses, the calibration in both
directions, the $98$ eliminations at $n=13$ and the $135$ at $n=15$, and the two Hensel
certificates.

\paragraph{Credits.} The row law in valuation form, the profile framework and the bound $12$ at
$n=13$ are from \cite{G57}, the bound $14$ at $n=15$ from \cite{G58}; the evaluation underlying the row law is that of \cite{RS,CMSV}. The
values at $n=5,7,9$ are due to Rees--Smyth \cite{RS}, Caley \cite{Ca} and Filaseta--Markovich \cite{FM}; the witness at
$n=9$ is Letac's \cite{Le}, those at $n=11$ are from \cite{CMSV}. The research and the writing were carried out with Claude (Anthropic); the computations are replayed by the ancillary verifier.

\end{document}